\documentclass[11pt,letterpaper]{article}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{mlmodern,eucal}
\usepackage[textwidth=6.3in,top=0.95in,bottom=0.95in]{geometry}
\usepackage{microtype}
\usepackage{array,enumitem}
\setlist[enumerate]{labelindent=\parindent,leftmargin=*,itemsep=.25em}
\makeatletter
\renewcommand{\@seccntformat}[1]{\csname the#1\endcsname.\ }
\renewcommand{\numberline}[1]{\hb@xt@\@tempdima{#1.\hfil}}
\renewcommand{\@maketitle}{%
  \begin{center}
    {\LARGE\bfseries\boldmath \@title\par}
    \medskip
    {\large\lineskip.5em\begin{tabular}[t]{c}\@author\end{tabular}\par}
    \ifx\@date\@empty\else
      \medskip
      {\large \@date\par}
    \fi
  \end{center}%
}
\makeatother

\usepackage[pdfusetitle,colorlinks,allcolors=blue]{hyperref}
\hypersetup{pdfsubject={Quantum topology}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv #1}}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Gal}{{\operatorname{Gal}}}
\newcommand{\Hom}{{\operatorname{Hom}}}
\newcommand{\SL}{{\operatorname{SL}}}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\RVol}{RVol}
\DeclareMathOperator{\DW}{DW}
\DeclareMathOperator{\lc}{lc}
\newcommand{\nint}[1]{\left\lfloor #1\right\rceil}
\let\leq\leqslant
\let\geq\geqslant
\let\subset\subseteq
\renewcommand{\pmod}[1]{{\ (\operatorname{mod}\ {#1})}}

\newcommand{\authorcontact}[3]{%
  \noindent\textsc{#1}, #2\\
  \textit{Email address:} \href{mailto:#3}{\texttt{#3}}\par
}
\newcommand{\authorinfo}{%
  \par\bigskip
  \begingroup
  \footnotesize
  \authorcontact{Yunpeng Meng}{Texas A\&M University}{meng.yun@tamu.edu}
  \medskip
  \authorcontact{Shuang Ming}{Beijing Institute of Mathematical Sciences and Applications}{sming@bimsa.cn}
  \medskip
  \authorcontact{Yilong Wang}{Beijing Institute of Mathematical Sciences and Applications}{wyl@bimsa.cn}
  \medskip
  \authorcontact{Tian Yang}{Texas A\&M University}{tianyang@math.tamu.edu}
  \endgroup
}

\title{Dijkgraaf--Witten invariants and hyperbolic volume}
\author{Yunpeng Meng, Shuang Ming, Yilong Wang, Tian Yang}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $M$ be an oriented complete hyperbolic $3$-manifold of finite volume. In this paper we give two formulas for the volume of $M$ in terms of the absolute values of Dijkgraaf--Witten invariants with gauge groups $\PSL_2(\F_p)$. For a twist of prime order $r$ we write the squared absolute value of the invariant as $P(2\cos(2\pi/r))$, where $P\in\Q[X]$ has least degree. Along a sequence of primes and twists independent of $M$, $\frac12\deg P$ is eventually the nearest integer to $\sqrt r$ times the simplicial volume of $M$. We also determine the leading coefficient of $P$. The second formula specifies the twists by inequalities on relative cycles in the finite groups.

Both formulas follow from a more general result on representation volumes. For a compact connected oriented $3$-manifold $M$ with empty or toroidal boundary the first formula gives the maximal absolute volume $\RVol(M)$ of a representation of $\pi_1(M)$ in $\PSL_2(\C)$ with unipotent boundary holonomy. Twists of prime power order determine the set of differences of representation volumes even if each squared absolute value is given only up to Galois conjugacy. For closed connected oriented aspherical $3$-manifolds $M$ and $N$ with $\RVol(N)>0$, every continuous homomorphism $f:\widehat{\pi_1(M)}\to\widehat{\pi_1(N)}$ has integer degree satisfying $|\deg f|\RVol(N)\leq\RVol(M)$.
\end{abstract}

{\small\tableofcontents}

\section{Introduction}\label{sec:intro}

Let $M$ be an oriented complete hyperbolic $3$-manifold of finite volume. We give two formulas for $\Vol(M)$ using the degrees of polynomials associated to its Dijkgraaf--Witten invariants.

For a finite group $G$ and $\omega\in H^3(G,\R/\Z)$, the Dijkgraaf--Witten invariant \cite{DW} of a closed oriented $3$-manifold $M$ is
\begin{equation}\label{eq:1.1}
 \DW_{G,\omega}(M)=\frac{1}{|G|}\sum_{\rho\in\Hom(\pi_1(M),G)}e^{2\pi i\langle\omega,\rho_*[M]\rangle}.
\end{equation}
Let $\mathcal G$ be $\PSL_2$ or $\SL_2$. In the volume formulas we take $G=\mathcal G(\F_p)$ and $\omega$ of order $r$, where $p$ and $r$ are primes, $r\geq11$ and $r\mid p-1$. For cusped $M$ we use the relative invariant \eqref{eq:2.2} on a compact core with the upper unipotent subgroup $U$ at each boundary torus, allowing both central signs for $\SL_2(\F_p)$.

Put $\zeta_r=e^{2\pi i/r}$ and $\alpha_r=\zeta_r+\zeta_r^{-1}$. Each action takes values in $\frac1r\Z/\Z$, so the invariant belongs to $\Q(\zeta_r)$. Its squared absolute value is fixed by complex conjugation. Since $\zeta_r$ is nonreal and satisfies $X^2-\alpha_r X+1=0$, the fixed field is $\Q(\alpha_r)$ and has degree $(r-1)/2$ over $\Q$. Thus $1,\alpha_r,\ldots,\alpha_r^{(r-3)/2}$ form a basis. There is a unique polynomial $P_{M,p,\omega}\in\Q[X]$ of degree less than $(r-1)/2$ such that
\begin{equation}\label{eq:1.2}
 P_{M,p,\omega}\left(2\cos\frac{2\pi}{r}\right)=|\DW_{G,\omega}(M)|^2.
\end{equation}
We put $d_{p,\omega}(M)=\deg P_{M,p,\omega}$, with value zero for the zero polynomial.

Let $v_3$ be the volume of a regular ideal tetrahedron. By Theorem~\ref{thm:1.2} we can choose the primes $p_n,r_n$ and twists $\omega_n$ of order $r_n$ independently of $M$ so that
\[
 \Vol(M)=\frac{v_3}{2}\lim_{n\to\infty}\frac{d_{p_n,\omega_n}(M)}{\sqrt{r_n}}.
\]
For $\SL_2(\F_{p_n})$ we use the pullback of $\omega_n$. In the second formula we let the twists vary subject to inequalities on relative cycles in the finite groups.

The Chen--Yang volume conjecture \cite[Conjecture~1.1]{CY} predicts that the Turaev--Viro invariants of $M$ satisfy
\[
 \Vol(M)=\lim_{\substack{r\to\infty\\r\ \mathrm{odd}}}\frac{2\pi}{r}\log\mathrm{TV}_r(M;q_r),\qquad q_r=e^{2\pi i/r}.
\]
For closed $M$, $\DW_{G,\omega}(M)$ is itself the Turaev--Viro invariant of the pointed spherical fusion category $\mathrm{Vec}_G^\omega$ \cite[Theorem~4.2]{Petit}. In our first formula $\deg P_{M,p_n,\omega_n}$ plays the role of $\log\mathrm{TV}_r(M;q_r)$ in the conjecture. When $r=r_n$, the argument of $P_{M,p_n,\omega_n}$ in \eqref{eq:1.2} is $q_r+q_r^{-1}$. It would be interesting to compare the two state sums directly for these values of $r$.

The two formulas in Theorem~\ref{thm:1.2} follow from Theorem~\ref{thm:1.1}, which relates the exponents in the Dijkgraaf--Witten sum to the signed volumes of representations. The holonomy of $M$ and its complex conjugate realize the two extreme volumes.

\subsection{Maximal representation volume}\label{sec:repvol}

Let $M$ now be a compact connected oriented $3$-manifold with empty or toroidal boundary. The limit of $d_{p_n,\omega_n}(M)/\sqrt{r_n}$ exists for every such $M$. To describe it, write $\mathcal V_{\mathcal G}(M)$ for the set of signed volumes $\Vol(\rho)$ of representations $\rho:\pi_1(M)\to\mathcal G(\C)$. We require the image of each peripheral subgroup to be conjugate into the upper unipotent subgroup. The trivial image is allowed. For $\SL_2(\C)$ we allow both central signs and take the volume after projection to $\PSL_2(\C)$. Put
\[
 \RVol_{\mathcal G}(M)=\max\{|v|\mid v\in\mathcal V_{\mathcal G}(M)\},\qquad
 \RVol(M)=\RVol_{\PSL_2}(M).
\]
For closed $M$, Derbez, Liu and Wang \cite[Theorem~1.1]{DLW} denote $\RVol(M)$ by $\mathrm{HV}(M)$. We recall the definition of $\Vol(\rho)$ in Section~\ref{sec:degree}.

The sets $\mathcal V_{\mathcal G}(M)$ are finite and symmetric about zero by Lemma~\ref{lem:3.1}. In the linear case the maximum is taken over the projective representations which lift. Denoting the simplicial volume of $M$ by $\|M,\partial M\|$, we have
\[
 \RVol_{\SL_2}(M)\leq\RVol(M)\leq v_3\|M,\partial M\|.
\]
Both inequalities are equalities if the interior of $M$ is hyperbolic of finite volume. In general one can have $\RVol(M)=0$ and $\|M\|>0$ even for closed irreducible $M$ \cite[Theorem~1.7(2)]{DLW}.

Let $E_{p,\omega}(M)$ be the set of integers $j$ with $|j|<r/2$ for which $\zeta_r^j$ occurs as a summand in \eqref{eq:1.1} or \eqref{eq:2.2}, apart from the normalization. Write $\nint{x}=\lfloor x+\frac12\rfloor$.

We also consider a condition on the twist which can be checked entirely in the finite group. For an integral relative bar $3$-cycle $z$ of $(G,U)$ let $k_\omega(z)$ be the integer in $(-\frac r2,\frac r2)$ determined by
\[
 e^{2\pi i\langle\omega,z\rangle}=\zeta_r^{k_\omega(z)}.
\]
Here we use the unique relative lift of $\omega$ of order $r$. Write $|z|_1$ for the sum of the absolute values of the coefficients of $z$ in the relative bar complex. For each choice of $\mathcal G$ let $\mathcal A_n$ be the set of triples $(p,r,\omega)$ as above with $r>64n^4$ such that
\begin{equation}\label{eq:1.3}
 |k_\omega(z)|\leq\nint{\sqrt r\,|z|_1}
\end{equation}
for every such $z$ with $|z|_1\leq n$.

\begin{thm}\label{thm:1.1}
There exist strictly increasing sequences of primes $p_n$ and $r_n$ with $r_n\mid p_n-1$, and classes $\omega_n\in H^3(\PSL_2(\F_{p_n}),\R/\Z)$ of order $r_n$, computable from $n$, such that $(p_n,r_n,\omega_n)\in\mathcal A_n$ for both groups. For $\SL_2(\F_{p_n})$ we use the pullback of $\omega_n$.

Let $M$ be a compact connected oriented $3$-manifold with empty or toroidal boundary. If $M$ has a simplicial triangulation with at most $n$ tetrahedra, then
\begin{equation}\label{eq:1.4}
 E_{p_n,\omega_n}(M)=\left\{\nint{\frac{\sqrt{r_n}}{v_3}v}\ \middle|\ v\in\mathcal V_{\mathcal G}(M)\right\}.
\end{equation}
The error in rounding each term of \eqref{eq:1.4} is less than $1/(8n)$. Moreover,
\begin{equation}\label{eq:1.5}
 \frac12 d_{p_n,\omega_n}(M)=\nint{\frac{\sqrt{r_n}}{v_3}\RVol_{\mathcal G}(M)},\qquad \left|\frac12 d_{p_n,\omega_n}(M)-\frac{\sqrt{r_n}}{v_3}\RVol_{\mathcal G}(M)\right|<\frac{1}{8n}.
\end{equation}
In particular, for every such $M$ we have
\begin{equation}\label{eq:1.6}
 \RVol_{\mathcal G}(M)=\frac{v_3}{2}\lim_{n\to\infty}\frac{d_{p_n,\omega_n}(M)}{\sqrt{r_n}}
\end{equation}
and
\begin{equation}\label{eq:1.7}
 \frac{\RVol_{\mathcal G}(M)}{v_3}\leq\inf_{n\geq1}\ \sup_{(p,r,\omega)\in\mathcal A_n}\frac{d_{p,\omega}(M)}{2\sqrt r}\leq\|M,\partial M\|.
\end{equation}
\end{thm}

Only one real algebraic number is needed at each step of \eqref{eq:1.6}. The primes and twists are chosen simultaneously for all the manifolds in the theorem and for both groups. Their construction uses the volumes of ideal tetrahedra with algebraic vertices. Once the twists have been chosen, the formula uses only the degree in \eqref{eq:1.2}. We give the construction in Section~\ref{sec:twists}.

Neither a triangulation of $M$ nor values of a regulator enter the definition of $\mathcal A_n$. The sets $\mathcal A_n$ are decreasing and each individual test is finite. We take the supremum in \eqref{eq:1.7} in $[0,+\infty]$. By Proposition~\ref{prop:2.3} it is finite for all sufficiently large $n$. Equivalently, one may first take the maximum over $p\leq L$, with the empty maximum taken to be zero, let $L$ tend to infinity, and then let $n$ tend to infinity. In Section~\ref{sec:gluing} we give an example for which the three terms in \eqref{eq:1.7} are $0$, $0$ and $2$, respectively.

\subsection{Hyperbolic volume}\label{sec:hypvol}

Let $M$ be an oriented complete hyperbolic $3$-manifold of finite volume. We use the same letter for $M$ and a compact core obtained by truncating its cusps. In this case
\[
 \RVol_{\SL_2}(M)=\RVol(M)=\Vol(M)=v_3\|M,\partial M\|.
\]
Thus the two bounds in \eqref{eq:1.7} agree. Together with \eqref{eq:1.6} this gives two formulas for the volume of $M$.

\begin{thm}\label{thm:1.2}
Let $M$ be as above and let $p_n,r_n,\omega_n$ be as in Theorem~\ref{thm:1.1}. If a compact core of $M$ has a simplicial triangulation with at most $n$ tetrahedra, then
\begin{equation}\label{eq:1.8}
 \frac12 d_{p_n,\omega_n}(M)=\nint{\frac{\sqrt{r_n}}{v_3}\Vol(M)},\qquad \left|\frac12 d_{p_n,\omega_n}(M)-\frac{\sqrt{r_n}}{v_3}\Vol(M)\right|<\frac{1}{8n}.
\end{equation}
For either group we have
\begin{equation}\label{eq:1.9}
 \frac{\Vol(M)}{v_3}=\lim_{n\to\infty}\frac{d_{p_n,\omega_n}(M)}{2\sqrt{r_n}}=\inf_{n\geq1}\ \sup_{(p,r,\omega)\in\mathcal A_n}\frac{d_{p,\omega}(M)}{2\sqrt r}.
\end{equation}
\end{thm}

For large $n$ the degree of $P_{M,p_n,\omega_n}$ is determined by the two extreme exponents in \eqref{eq:1.4}. For the leading coefficient we also need their multiplicities. In the hyperbolic case volume rigidity identifies the projective representations of maximal and minimal volume up to conjugacy. Counting the reductions of these two conjugacy classes gives the following result.

\begin{thm}\label{thm:1.3}
The sequences in Theorem~\ref{thm:1.1} can be chosen so that for each oriented complete hyperbolic $3$-manifold $M$ of finite volume the leading coefficient of $P_{M,p_n,\omega_n}$ is, for all sufficiently large $n$,
\begin{equation}\label{eq:1.10}
 \left(\frac{p_n-1}{2}\right)^{2b}\begin{cases}4&\text{for }\PSL_2(\F_{p_n}),\\ 2^{2h}&\text{for }\SL_2(\F_{p_n}),\end{cases}
\end{equation}
where $b$ is the number of cusps of $M$ and $h=\dim_{\F_2}H^1(M,\F_2)$.
\end{thm}

In particular $b$ can be recovered by taking the $r_n$-adic valuation of the leading coefficient and dividing by $2v_{r_n}(p_n-1)$. The threshold in Theorem~\ref{thm:1.3} may depend on $M$. The error estimate in \eqref{eq:1.8} holds as soon as the triangulation bound is satisfied.

\subsection{Galois conjugacy and mapping degree}

In the squared absolute value of the invariant a pair of summands $\zeta_r^j$ and $\zeta_r^k$ contributes $\zeta_r^{j-k}$, apart from the normalization. By \eqref{eq:1.4} this leads to differences of representation volumes.

In \eqref{eq:1.2} we use the given embedding of the cyclotomic field in $\C$. We now allow the embedding to vary with the twist. We take $G=\PSL_2(\F_p)$ and allow twists of any prime power order relatively prime to $p$. The same boundary condition applies since $|U|=p$. Let
\[
 D_M=\{v-v'\mid v,v'\in\mathcal V_{\PSL_2}(M)\}.
\]
The largest element of $D_M$ is $2\RVol(M)$.

\begin{thm}\label{thm:1.4}
Let $M$ and $N$ be compact connected oriented $3$-manifolds with empty or toroidal boundary. Suppose that for every sufficiently large prime $p$ and every $\omega\in H^3(\PSL_2(\F_p),\R/\Z)$ of prime power order relatively prime to $p$, the numbers
\[
 |\DW_{G,\omega}(M)|^2\qquad\text{and}\qquad|\DW_{G,\omega}(N)|^2
\]
are Galois conjugate over $\Q$. Then $D_M=D_N$. In particular $\RVol(M)=\RVol(N)$, and if $M$ and $N$ are hyperbolic of finite volume, then $\Vol(M)=\Vol(N)$.
\end{thm}

The conjugating automorphism may depend on both $p$ and $\omega$. Thus it suffices to know the minimal polynomials of the squared absolute values. The argument also gives the following application to continuous homomorphisms. We use the profinite mapping degree of Xu \cite[Definition~6.1]{XuDegree}, defined by the induced map on fundamental classes with coefficients in $\widehat{\Z}$.

\begin{thm}\label{thm:1.5}
Let $M$ and $N$ be closed connected oriented aspherical $3$-manifolds with $\RVol(N)>\nobreak 0$. For every continuous homomorphism $f:\widehat{\pi_1(M)}\to\widehat{\pi_1(N)}$, the profinite degree of $f$ belongs to the diagonal copy of $\Z$ in $\widehat{\Z}$ and satisfies
\begin{equation}\label{eq:1.11}
 (\deg f)D_N\subseteq D_M,\qquad |\deg f|\RVol(N)\leq\RVol(M).
\end{equation}
If $\deg f\ne0$, the image is open and its index divides $|\deg f|$.
\end{thm}

We show in Corollary~\ref{cor:5.2} that it suffices to assume $\|N\|>0$. For a continuous map between the manifolds the volume inequality follows by pulling back representations \cite[Theorem~1.1(4)]{DLW}. For a homomorphism of profinite completions we instead pull back representations into finite groups and compare the differences of their actions. When $N$ is hyperbolic we obtain
\[
 |\deg f|\Vol(N)\leq\RVol(M)\leq v_3\|M\|.
\]
If $M$ is also hyperbolic, this gives $|\deg f|\Vol(N)\leq\Vol(M)$. In the case of an isomorphism between the profinite completions of two hyperbolic $3$-manifold groups, equality of volumes also follows from the stronger rigidity result announced by Xu \cite[Theorem~1.2]{XuRigidity} and Mostow rigidity.

\subsection{Outline of the proof}

Write $j_+$ and $j_-$ for the largest and smallest elements of $E_{p,\omega}(M)$. If $j_+-j_-<(r-1)/2$, then
\[
 d_{p,\omega}(M)=j_+-j_-.
\]
Indeed, for $l>0$ the sum $\zeta_r^l+\zeta_r^{-l}$ is a monic polynomial of degree $l$ in $\zeta_r+\zeta_r^{-1}$. If $j_+>j_-$, the pair of extreme exponents contributes a positive coefficient in degree $j_+-j_-$. If $j_+=j_-$, the polynomial is constant.

The main point is to choose the primes and twists so that \eqref{eq:1.4} holds. Complex conjugation changes the sign of the volume. Hence $j_+=-j_-$ and $j_+$ is the nearest integer to $\sqrt{r_n}\,\RVol_{\mathcal G}(M)/v_3$. For the upper bound in \eqref{eq:1.7} we apply \eqref{eq:1.3} to the images of integral cycles representing multiples of the fundamental class.

We regard relative bar cycles of length at most $n$ as solutions of finitely many systems of matrix equations. On each of a finite number of pieces the signed volume is constant. Over a finite field we prove the corresponding constancy of the actions by restricting to a curve. A rational function on the curve allows us to compare the sums of the classes over two fibers. We then use the action of Frobenius on the Jacobian of the curve and on the third homology of $\SL_2$ over the algebraic closure of the finite field. It follows that one algebraic point on each piece suffices for both computations.

We next show that an integral linear function of the volumes of these points can be realized modulo a given integer by a single twist. We divide the corresponding classes in $H_3(\SL_2(\overline{\Q}),\Z)$ and compare the divisions with their Galois conjugates. The Chebotarev density theorem gives a prime at which this comparison is given by Frobenius. For this argument we need the divisibility of $H_3(\SL_2(\overline{\Q}),\Z)$, a description of its torsion and the finite generation of the subgroup fixed by the Galois group of a number field. We recall these facts in Lemma~\ref{lem:4.1}.

For Theorem~\ref{thm:1.1} we choose $r$ so that the multiples by $\sqrt r/v_3$ of a basis of the group of volumes are simultaneously close to integers. Rounding on the basis gives the required integral linear function. For Theorem~\ref{thm:1.2} we use the holonomy and its complex conjugate to identify the two extreme volumes. For Theorem~\ref{thm:1.3} we use volume rigidity to count the representations giving the two extreme exponents after reduction to a finite field.

For Theorem~\ref{thm:1.4} we choose an integral linear function separating all the differences under consideration and use it modulo powers of every prime. Unless both sets of differences are zero, the ratio of the largest absolute values in the two resulting sets of integers is a unit at every prime and hence equals one. For Theorem~\ref{thm:1.5} we use arbitrary moduli and the inclusion of the sets of action differences induced by $f$.

\subsection{Related work}

Liu \cite{Liu} relates the Borel regulator and finite quotients of hyperbolic $3$-manifold groups. Calegari, Garoufalidis and Zagier \cite{CGZ} study the reduction of classes in $K_3$ of number fields and their relation with cyclic dilogarithms. Simultaneous reductions in odd algebraic $K$-groups also occur in the work of Banaszak, Gajda and Kraso\'n \cite{BGK}. At the primes $p\equiv1\pmod r$ used here the $r$-primary part of the third homology of $\SL_2(\F_p)$ comes from the diagonal subgroup. Its image in the finite field Bloch group is zero \cite{Hutchinson}.

For finite gauge theory, Karuo \cite{Karuo} studies a reduced Dijkgraaf--Witten invariant of twist knots. Nicosanti, Putrov and Quenta-Raygada \cite{NPQ} conjecture a relation between the Dijkgraaf--Witten invariants with gauge groups $\SL_2(\F_q)$ and the asymptotics of the $\mathrm{SU}(2)$ Reshetikhin--Turaev invariants of closed $3$-manifolds without hyperbolic pieces. They prove a weaker statement for spherical $3$-manifolds. For the hyperbolic $3$-manifold obtained by $-\frac12$-surgery on the figure-eight knot, they point out in \cite[Section~4.6]{NPQ} that the $\SL_2(\C)$ Chern--Simons invariant of a lift of the holonomy is nonreal, whereas the Dijkgraaf--Witten action takes values in $\Q/\Z$.

The twists for $\SL_2(\F_p)$ in Theorem~\ref{thm:1.1} are multiples of the twist in \cite[(2.20)]{NPQ}. Indeed, by \cite[(2.23) and (2.26)]{NPQ} its restriction to the diagonal subgroup is $-12$ times a generator of $H^3(\F_p^\times,\R/\Z)$. Since $r\geq11$ and $r\mid p-1$, the index $p(p+1)$ of this subgroup is prime to $r$ and the assertion follows by transfer. Our choice of primes and multiples gives $\frac{v_3}{\sqrt{r_n}}j_\pm\to\pm\RVol_{\SL_2}(M)$, with limit $\pm\Vol(M)$ in the hyperbolic case.

For a closed manifold whose fundamental group has $a$ generators, \eqref{eq:1.1} gives $|\DW_{G,\omega}(M)|\leq |G|^{a-1}$. The volume in \eqref{eq:1.6} comes from the cyclotomic expansion of the invariant. In Section~\ref{sec:evaluations} we obtain a growth formula by evaluating the polynomial at $p+p^{-1}$ and a homological consequence by evaluating it at $2$.

For general $M$ the distinction between $\RVol(M)$ and $v_3\|M\|$ already occurs for a gluing of two knot exteriors. Kalfagianni, Marasinghe and Wong \cite[Theorem~1.3 and Corollary~4.4]{KMW} show that the Turaev--Viro invariants of the manifold in Section~\ref{sec:gluing} have positive exponential growth although all its representation volumes vanish. We show that in this example the polynomial in \eqref{eq:1.2} is constant for every choice of the primes and twist under consideration.

\section{The degree of the Dijkgraaf--Witten invariant}\label{sec:degree}

\subsection{The boundary condition}

For a field $K$ of characteristic different from two let
\[
 U(K)=\left\{\pm\begin{pmatrix}1&a\\0&1\end{pmatrix}\ \middle|\ a\in K\right\}.
\]
Let $(\mathcal G(K),\mathcal U(K))$ denote either $(\SL_2(K),U(K))$ or its quotient by the central subgroup $\{\pm I\}$. We put $G=\mathcal G(\F_p)$ and $U=\mathcal U(\F_p)$. All groups in the bar complexes below are discrete.

We use the unnormalized inhomogeneous bar complex, including symbols with an identity entry. The relative complex is $C_*(G,U)=C_*(G)/C_*(U)$ with the quotient basis. Thus a chain $z\in C_3(G)$ represents a relative cycle if $\partial z\in C_2(U)$. Since $|U|$ is $p$ or $2p$, the positive-dimensional homology of $U$ with coefficients in $\Z_{(r)}$ vanishes. Consequently,
\begin{equation}\label{eq:2.1}
 H_3(G,\Z_{(r)})\longrightarrow H_3(G,U;\Z_{(r)})
\end{equation}
is an isomorphism. An order $r$ class $\omega$ defines a homomorphism from the group on the left to $\frac1r\Z/\Z$ by the universal coefficient theorem. We evaluate it on relative cycles by inverting \eqref{eq:2.1}. Explicitly, choose a chain $c$ in $U$ with coefficients in $\Z_{(r)}$ such that $\partial c=\partial z$. Then
\[
 \langle\omega,z\rangle=\langle\omega,[z-c]\rangle.
\]
Two choices of $c$ differ by a cycle which bounds in $U$ with these coefficients. Since $\R/\Z$ is divisible, restriction from relative to absolute cohomology in degree three is dual to the map on integral homology. By \eqref{eq:2.1} it is an isomorphism on the $r$-primary parts. Thus the pairing above gives the unique relative lift of order $r$. For the projective group the same argument applies at every prime $\ell\ne p$.

Let $T_1,\ldots,T_b$ be the boundary components of $M$. Choose base points and paths inducing $\iota_j:\pi_1(T_j)\to\pi_1(M)$. Denote by $X_M(K)$ the set of tuples
\[
 x=(\rho,g_1,\ldots,g_b),\qquad \rho:\pi_1(M)\longrightarrow\mathcal G(K),\qquad g_j\in\mathcal G(K),
\]
such that $g_j^{-1}\rho(\iota_j(\pi_1(T_j)))g_j\subseteq\mathcal U(K)$ for every $j$. Let $z(x)$ be the image of $[M,\partial M]$ under the corresponding map of pairs to $(B\mathcal G(K),B\mathcal U(K))$. The $g_j$ give the conjugating homotopies at the boundary. We use the subgroup boundary condition of Dijkgraaf--Witten theory \cite{FSV} with normalization
\begin{equation}\label{eq:2.2}
 \DW_{G,\omega}(M)=\frac1{|G||U|^b}\sum_{x\in X_M(\F_p)}\zeta_r^{k_\omega(z(x))}.
\end{equation}
Changing the paths permutes the tuples by multiplication of the boundary frames. The denominator accounts for simultaneous conjugation and independent changes of the frames on the right by elements of $U$. For $b=0$ this is \eqref{eq:1.1}. For the projective group and a twist of arbitrary order prime to $p$ we use the exponential of the pairing as in \eqref{eq:1.1}.

For $K=\C$ consider the bounded volume cocycle
\[
 [a|b|c]\longmapsto\operatorname{vol}(\infty,a\infty,ab\infty,abc\infty),
\]
where $\operatorname{vol}$ is the signed volume of the ideal tetrahedron. The cocycle vanishes on $\mathcal U(\C)$ since this group fixes $\infty$. We denote its evaluation on $z(x)$ by $V(z(x))$. This number depends only on $\rho$. Indeed, the map from relative to absolute bounded cohomology of $M$ is an isomorphism in degree three since the boundary groups are amenable \cite[Theorem~1]{BBFIPP}. The absolute class is the pullback by $\rho$ of the bounded volume class. Thus $V(z(x))=\Vol(\rho)$.

\begin{lemma}\label{lem:2.1}
For $x\in X_M(K)$, the classifying map on relative integral homology can be realized by a chain map of norm at most one in the $\ell^1$-norm.
\end{lemma}

\begin{proof}
Choose a path from the base point to each point of $M$. At a point of $T_j$ use the chosen path to its base point followed by a path in $T_j$. Write $\gamma_v$ for the path to $v$. Put $g_v=g_j$ on $T_j$ and $g_v=I$ off the boundary. Label a singular edge $e$ from $v$ to $w$ by
\[
 g_v^{-1}\rho(\gamma_v e\gamma_w^{-1})g_w.
\]
Boundary edges have labels in $\mathcal U(K)$. On a singular simplex the labels satisfy $A_{ij}A_{jk}=A_{ik}$ for $i<j<k$. Send the simplex to the bar symbol given by its consecutive edges. The face equations give a chain map, and the induced maps on loops and boundary paths are the ones specified by $x$. Each simplex contributes one symbol or zero in the relative quotient.
\end{proof}

In particular the same map with real coefficients gives $|\Vol(\rho)|\leq v_3\|M,\partial M\|$ by taking the infimum over relative fundamental cycles.

\subsection{The extreme exponents}

For $j\in\Z$ with $|j|<\frac r2$, let
\[
 a_j=\frac{|\{x\in X_M(\F_p)\mid k_\omega(z(x))=j\}|}{|G||U|^b}.
\]
The trivial representation gives $a_0>0$. Thus $E_{p,\omega}(M)=\{j\mid a_j>0\}$ is nonempty. Write $j_+$ and $j_-$ for its largest and smallest elements.

\begin{lemma}\label{lem:2.2}
If $j_+-j_-<\frac{r-1}{2}$, then
\[
 d_{p,\omega}(M)=j_+-j_-,\qquad \lc(P_{M,p,\omega})=a_{j_+}a_{j_-},
\]
where $\lc$ denotes the leading coefficient.
\end{lemma}

\begin{proof}
Put $C_0(X)=2$, $C_1(X)=X$ and $C_{j+1}(X)=XC_j(X)-C_{j-1}(X)$. For $j\geq1$, $C_j$ is monic of degree $j$ and $C_j(t+t^{-1})=t^j+t^{-j}$. Extend $a_j$ by zero. By \eqref{eq:2.2}, the polynomial
\begin{equation}\label{eq:2.3}
 \sum_j a_j^2+\sum_{l=1}^{j_+-j_-}\left(\sum_j a_{j+l}a_j\right)C_l(X)
\end{equation}
takes the value $|\DW_{G,\omega}(M)|^2$ at $\zeta_r+\zeta_r^{-1}$. The degree assumption and uniqueness in \eqref{eq:1.2} identify it with $P_{M,p,\omega}$. If $j_+>j_-$ only one pair enters the last coefficient. If $j_+=j_-$ the polynomial is the constant $a_{j_+}^2$.
\end{proof}

\subsection{The upper bound by the simplicial volume}

\begin{prop}\label{prop:2.3}
For every compact connected oriented $3$-manifold $M$ with empty or toroidal boundary,
\[
 \inf_{n\geq1}\ \sup_{(p,r,\omega)\in\mathcal A_n}\frac{d_{p,\omega}(M)}{2\sqrt r}\leq\|M,\partial M\|.
\]
\end{prop}

\begin{proof}
Fix integral relative singular cycles representing $[M,\partial M]$ and $m[M,\partial M]$, with $m\geq1$. Denote their norms by $L_1$ and $L_m$. For $n\geq\max\{L_1,L_m,m\}$ and a triple in $\mathcal A_n$, put $j=k_\omega(z(x))$ for $x\in X_M(\F_p)$. Lemma~\ref{lem:2.1} applied to the first cycle gives $|j|\leq\sqrt r L_1+\frac12$. In particular,
\[
 m|j|\leq n^2\sqrt r+\frac n2<\frac r4
\]
since $r>64n^4$. Thus $mj$ is already the representative between $-\frac r2$ and $\frac r2$ of the action on the second cycle. Applying \eqref{eq:1.3} to this cycle gives
\[
 |j|\leq\frac{\sqrt r L_m}{m}+\frac1{2m}.
\]
The first bound also gives $j_+-j_-<\frac{r-1}{2}$. Lemma~\ref{lem:2.2} therefore implies
\[
 \frac{d_{p,\omega}(M)}{2\sqrt r}\leq\frac{L_m}{m}+\frac1{2m\sqrt r}.
\]
Take the supremum and let $n$ tend to infinity. The infimum of $L_m/m$ over all such cycles is the simplicial volume. Indeed any real fundamental cycle differs from a fixed integral one by a relative boundary. Approximate the coefficients of a finite chain giving that boundary by rational numbers and then clear denominators.
\end{proof}

\subsection{A gluing of two knot exteriors}\label{sec:gluing}

Let $E_{3_1}$ and $E_{4_1}$ be the exteriors of the right-handed trefoil and the figure-eight knot. Use meridian--longitude coordinates on both boundary tori. Following Kalfagianni, Marasinghe and Wong \cite[(12)--(13) and Corollary~4.4]{KMW}, take
\[
 M=E_{3_1}\cup_\varphi E_{4_1},\qquad \varphi_*(\mu_{3_1})=-\mu_{4_1},\qquad \varphi_*(\lambda_{3_1})=3\mu_{4_1}+\lambda_{4_1}.
\]
They show that $\RVol(M)=0$ and $\|M\|=2$. In this example one can see the vanishing directly in the finite groups.

\begin{prop}\label{prop:2.4}
For this $M$, every homomorphism $\rho:\pi_1(M)\to\PSL_2(\F_p)$ with $p$ odd satisfies $12\rho_*[M]=0$. In particular, for either group and every twist of prime order $r\geq11$ with $r\mid p-1$,
\[
 \DW_{G,\omega}(M)=\frac{|\Hom(\pi_1(M),G)|}{|G|},\qquad d_{p,\omega}(M)=0.
\]
\end{prop}

\begin{proof}
Write the trefoil group as $\langle x,y\mid x^2=y^3\rangle$. The regular fiber is $h=x^2=y^3$, of slope $6\mu_{3_1}+\lambda_{3_1}$. If $\rho(h)\ne1$, lifts of $\rho(x)$ and $\rho(y)$ to $\SL_2(\F_p)$ commute with a common nonscalar lift of $\rho(h)$, since their respective powers agree with it up to sign. The centralizer of a nonscalar $2\times2$ matrix is commutative. Thus the image of the trefoil group is abelian and $\rho(\lambda_{3_1})=1$.

In either case $\rho$ kills a slope on the gluing torus, namely $h$ or $\lambda_{3_1}$. Fill both pieces along this slope. The map of the torus to $B\PSL_2(\F_p)$ extends to the filling solid torus. Using the same extension with opposite orientations on the two sides, we see that the images of the two filled fundamental classes add to $\rho_*[M]$. On the trefoil side the representation factors through $(\Z/2)*(\Z/3)$ if we fill along $h$ and through $\Z$ in the abelian case. Their third homology groups are $\Z/2\oplus\Z/3$ and zero, respectively.

On the figure-eight side the slopes are $-3$ and $3$, respectively. Both fillings are Seifert fibered over $S^2(3,3,4)$ \cite[Figure~19]{MW} and have first homology $\Z/3$. If the regular fiber maps to the identity, the representation factors through the triangle group $\Delta(3,3,4)$. Its action on the hyperbolic plane gives
\[
 H_3(\Delta(3,3,4),\Z)\cong\Z/3\oplus\Z/3\oplus\Z/4.
\]
Indeed, take the tessellation by triangles of angles $\pi/3,\pi/3,\pi/4$. Only vertices have nontrivial stabilizers. There are three such orbits, with cyclic stabilizers of orders $3,3,4$. In total degree three only the term $(0,3)$ of the equivariant cellular spectral sequence can be nonzero, and no differential meets it.

Otherwise, choose a nonscalar lift $A$ of the image of the regular fiber. Since the fiber is central, conjugation by any lift of an element of the image takes $A$ to $\pm A$. The sign gives a homomorphism to $\Z/2$, which is trivial since the first homology is $\Z/3$. The image is therefore abelian of order dividing three. This proves $12\rho_*[M]=0$.

The pairing with any twist of prime order $r\geq11$ is now zero. For the linear group use the projection to the projective group, which induces an isomorphism on homology with coefficients in $\Z_{(r)}$. The assertions follow from \eqref{eq:1.1} and \eqref{eq:1.2}.
\end{proof}

For this $M$ the supremum in \eqref{eq:1.7} is therefore zero for every $n$ and either group, whereas $\|M\|=2$.

\section{Relative cycles and their reductions}\label{sec:cycles}

\subsection{Systems of matrix equations}

We describe finitely many systems of equations associated to the integer $n$.
They will serve two purposes. Their solutions include all the cycles in
\eqref{eq:1.3} and, for each triangulation with at most $n$ tetrahedra, they
include all the terms of \eqref{eq:2.2}.

Take $s\leqslant n$ ordered tetrahedra, each with a sign
$\epsilon_\sigma\in\{1,-1\}$. Label the six increasing edges of each tetrahedron
by indices in $\{1,\ldots,6s\}$, allowing repetitions. For each index introduce
a matrix of determinant one. Denote the matrix on the edge $ij$ by $A_{ij}$.
On each tetrahedron impose
\[
 A_{ij}A_{jk}=A_{ik},\qquad i<j<k.
\]
In the projective case the matrices are lifts of the edge labels. Allow a sign on the right of each equation and take all choices of signs. Thus one lifts the individual labels without requiring a lift of the representation. Pair some faces with opposite induced signs and identical
ordered triples of edge indices. Require every edge of every unpaired face to
take values in $U(K)$, specifying either sign on the diagonal. This gives
affine systems over $\Z[\frac12]$. Use all the choices above for both groups.

A solution gives the chain
\begin{equation}\label{eq:3.1}
 z=\sum_\sigma\epsilon_\sigma[A_{01}|A_{12}|A_{23}]
\end{equation}
with entries taken in $\mathcal G(K)$. Since
\[
 \partial[a|b|c]=[b|c]-[ab|c]+[a|bc]-[a|b],
\]
the paired faces cancel and the remaining faces lie in $\mathcal U(K)$.
For $K=\C$, put
\begin{equation}\label{eq:3.2}
 V(z)=\sum_\sigma\epsilon_\sigma\, \operatorname{vol}(\infty,A_{01}\infty,A_{01}A_{12}\infty, A_{01}A_{12}A_{23}\infty).
\end{equation}
We take the signed volume to be zero at repeated vertices and use
$\operatorname{vol}(\infty,0,1,u)=\mathcal D(u)$, where $\mathcal D$ is
the Bloch--Wigner dilogarithm. In particular $|V(z)|\leqslant sv_3$.

\begin{lemma}\label{lem:3.1}
For the systems of length at most $n$ the following hold.
\begin{enumerate}
\item Every integral relative bar $3$-cycle of positive norm at most $n$
has the form \eqref{eq:3.1} with $s=|z|_1$.
\item An ordered simplicial triangulation of $M$ with at most $n$ tetrahedra
specifies a subcollection of the systems for which the relative classes of
the solutions are exactly the $z(x)$ for $x\in X_M(K)$. The set of values of $V$
on the complex solutions of this subcollection is $\mathcal V_{\mathcal G}(M)$. It is finite with maximum
$\RVol_{\mathcal G}(M)$ and minimum $-\RVol_{\mathcal G}(M)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1) use the representative in the quotient basis and expand a term of
coefficient $m$ into $|m|$ terms of coefficient $\operatorname{sgn}(m)$.
Complete $[a|b|c]$ to a tetrahedron using the edges $ab,bc,abc$. Pair the
canceling occurrences of every face outside $\mathcal U(K)$. Equal faces
have equal first two labels and hence the same third label. Take one index
for each distinct group element used on the edges. In the projective case
choose one lift for each index. This constructs one of the stated systems,
including when some of the labels are identities.

For (2) use one index per edge of the triangulation, the orientations of the
tetrahedra and the actual face pairings. The construction of
Lemma~\ref{lem:2.1} gives the labels from a tuple $x$. Conversely a solution
defines a functor on the fundamental groupoid of the vertices by the
edge-path presentation. Its boundary paths have labels in $\mathcal U(K)$.
Choosing base vertices and paths gives a tuple $x$ inducing the same map of
pairs up to homotopy. Passing to projective labels removes the signs in the face equations.

By the definition in Section~\ref{sec:degree} the signed volume of the
representation is given by \eqref{eq:3.2}. By Proposition~\ref{prop:3.5}(1)
below there are only finitely many values. Complex conjugation preserves the systems and changes
the sign of $V$. This gives the two extremes.
\end{proof}

\subsection{From relative cycles to absolute cycles}

We give one construction for all the orders of twists used below. In the
linear case first project the labels to the projective group. This preserves
the signed volume and the evaluation of pullback twists.

Let $A$ be a domain in which $2$ is a unit. Denote by $E_2(A)$ the subgroup
generated by the elementary matrices and by $P(A)$ its quotient by
$\{\pm I\}$. An edge matrix belongs to $E_2(A)$ if one of its entries is a
unit, by elementary row and column operations. We shall always arrange this
on the pieces of the systems. Over a field $E_2(A)=\SL_2(A)$.

\begin{lemma}\label{lem:3.2}
There is a natural homomorphism
\[
 J_A:H_3(P(A),\Z)\longrightarrow H_3(\SL_2(A),\Z)
\]
given by taking four times any lift to $E_2(A)$ and then including into
$\SL_2(A)$. In characteristic zero a solution over $A$ as above gives an
integral class $\beta(z)\in H_3(\SL_2(A),\Z)$ with the following properties.
\begin{enumerate}
\item At a complex point the signed volume of $\beta(z)$ is $60V(z)$.
\item Under a homomorphism $A\to\F_p$ the image of $\beta(z)$ is
\begin{equation}\label{eq:3.3}
 15J_{\F_p}(z_p)\qquad\text{in }H_3(\SL_2(\F_p),\Z_{(\ell)}) \qquad(\ell\neq p),
\end{equation}
where $z_p$ is the absolute preimage of the reduced projective cycle by
\eqref{eq:2.1} at $\ell$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the homology spectral sequence of the central extension with kernel
$\{\pm I\}$ the only possible targets of differentials from $(3,0)$ are
subquotients of $H_1(P(A),\Z/2)$ and $H_2(\{\pm I\},\Z)$. Both vanish.
Indeed every elementary matrix is a square since $2$ is invertible. Thus
$H_3(E_2(A),\Z)\to H_3(P(A),\Z)$ is onto. The other possible nonzero terms
in total degree three are at $(2,1)$ and $(0,3)$, each killed by two. Hence
the kernel is killed by four. This proves the assertion about $J_A$,
including naturality.

To fill the boundary use the group $D(A)=A_{\mathrm{add}}\rtimes_4\Z$.
Map it to $P(A)$ by sending the additive group to the upper unipotent
subgroup and the generator to $\operatorname{diag}(2,\frac12)$. In
characteristic zero the homology of $A_{\mathrm{add}}$ in degree two is
its exterior square, since it is a union of finitely generated free abelian
groups. Conjugation by the generator acts on this exterior square by $16$
and acts trivially on its image in $H_2(D(A),\Z)$. Consequently $15\partial z$
bounds a chain in $D(A)$. Subtract the image of any such chain from $15z$
and apply $J_A$. This defines $\beta(z)$ for the chosen filling. The filling
fixes $\infty$ and contributes zero to the volume. Projection of the
fourfold lift multiplies the class by four, proving (1).

Over $\F_p$ one can instead fill $15\partial z$ in the upper unipotent
subgroup with coefficients in $\Z_{(\ell)}$. The two fillings differ by a
boundary in $D(\F_p)$, since its normal additive subgroup has order $p$
and the quotient is infinite cyclic. In particular
$H_3(D(\F_p),\Z_{(\ell)})=0$. This proves (2).
\end{proof}

\subsection{Third homology over finite fields}

In this subsection and the next let $k=\overline{\F}_p$ and $\ell\neq p$
be a prime. Use coefficients in $\Z_{(\ell)}$.

\begin{lemma}\label{lem:3.3}
For a power $s$ of $p$ and $N\geqslant 2$ the maps
\[
 H_3(\SL_2(\F_s))\longrightarrow H_3(\SL_2(k)) \longrightarrow H_3(\SL_N(k))
\]
are injective. The first group is cyclic of order $\ell^{v_\ell(s^2-1)}$.
The second is isomorphic to $\Z[\frac1\ell]/\Z$ and the automorphism
$a\mapsto a^s$ of $k$ acts on it by multiplication by $s^2$.
\end{lemma}

\begin{proof}
Let $S$ be a Sylow $\ell$-subgroup of $\SL_2(\F_s)$. By transfer $H_3(S)$
maps onto $H_3(\SL_2(\F_s))$. We show that $H_3(S)$ is cyclic of order $|S|$
and maps injectively to $H_3(G)$ for $G=\SL_N(\F_{s^d})$, $d\geqslant1$.

Take a Sylow $\ell$-subgroup $P$ of $G$ containing $S$. We first explain
how to lift its defining representation to $\C$. Over $k$ every
representation of a finite $\ell$-group has a basis in which the matrices
are monomial with nonzero entries roots of unity of $\ell$-power order.
Indeed by complete reducibility it suffices to consider a faithful
irreducible representation, passing to a quotient if necessary. We argue
by induction on the order of the group. For an abelian group the assertion
is immediate. Otherwise adjoin to the center a representative of a nontrivial
central element of the quotient by the center. This gives a noncentral
abelian normal subgroup. Its character spaces are permuted transitively and
there are at least two by faithfulness. Apply induction to the action of
the stabilizer on one space and transport the basis to the other spaces by
coset representatives.

Identify the roots of unity of $\ell$-power order in $k$ with those in
$\C$. Replace the nonzero entries of the monomial matrices by the
corresponding complex roots. This gives a representation with the
corresponding eigenvalues, as one sees on each cycle of the permutation.
In particular elements of $P$ conjugate in $G$ have the same character in
the lift.

On $S$ the lift is the sum of the lifted two-dimensional representation
and $N-2$ trivial representations, by equality of characters. The
two-dimensional lift acts freely on the unit $3$-sphere for an invariant
Hermitian metric. Indeed a matrix of order prime to $p$ in $\SL_2(\F_s)$
with eigenvalue one is the identity. The ordinary second Chern class of
this lift is the Euler class of the sphere bundle over $BS$. The total
space is homotopy equivalent to $S^3/S$, and restriction to the fiber in
degree three is multiplication by $|S|$, the degree of the covering. The
Gysin sequence therefore gives
\[
 H^4(S,\Z_{(\ell)})=\Z/|S|
\]
with generator the restriction to $S$ of the second Chern class $c_2$ of
the lift on $P$. By the double coset formula,
\[
 \operatorname{res}^G_S\operatorname{cor}^G_P c_2 =[G:P]\operatorname{res}^P_S c_2.
\]
In fact the two restricted representations on each intersection have equal
characters, and the indices of the intersections in $S$ sum to $[G:P]$.
This index is prime to $\ell$. Fourth cohomology of a finite group with
these coefficients is dual to third homology with values in
$\Z[\frac1\ell]/\Z$, proving both assertions about $S$.

Since $|\SL_2(\F_s)|=s(s^2-1)$, taking direct limits gives the injections
and the asserted groups. On a cyclic diagonal subgroup of $\ell$-power
order the second Chern class is $-u^2$, where $u$ is the first Chern class
of a faithful character. This generates fourth cohomology. These cyclic
subgroups therefore inject on third homology and exhaust the limit in rank
two, since their orders are unbounded. On them the $s$-power map
multiplies $u$ by $s$, and hence $u^2$ by $s^2$.
\end{proof}

\subsection{Constancy over finite fields}

\begin{lemma}\label{lem:3.4}
Let $Y$ be a smooth irreducible affine variety over $k$. For any
$c\in H_3(\SL_2(k[Y]),\Z_{(\ell)})$ the class
\[
 x_*c\in H_3(\SL_2(k),\Z_{(\ell)})
\]
obtained by evaluating at $x\in Y(k)$ is independent of $x$.
\end{lemma}

\begin{proof}
We first consider the case of a smooth irreducible affine curve $Y=C$.
Let $\overline C$ be its smooth projective completion and
$S=\overline C\setminus C$. For a divisor supported on $C$ put
\[
 L\left(\sum_x n_x[x]\right)=\sum_x n_x\,x_*c.
\]
We claim that $L(\operatorname{div}u)=0$ whenever a rational function $u$
on $\overline C$ takes the value $1$ at every point of $S$. We may assume
that $u$ is nonconstant. The function
\[
 t=\frac{1}{u-1}
\]
gives a finite map $\overline C\to\mathbb P^1$ of degree $d$. The
preimage $C'$ of $\mathbb A^1$ lies in $C$. The ring $k[C']$ is a
finite free $k[t]$-module of rank $d$, since it is torsion-free.
Restriction of scalars gives homomorphisms
\[
 \SL_2(k[C])\longrightarrow\SL_2(k[C'])\longrightarrow\SL_{2d}(k[t]).
\]
The determinant of the last matrix is the norm of the original determinant.
By Knudson's homotopy invariance theorem \cite[Theorem~3.4]{Knudson},
evaluations at any two elements of $k$ induce the same map on homology,
since both are inverse to the map induced by constants. See also
\cite[Theorem~1.1]{Wendt}.

At $a\in k$ the specialized module is the direct sum of the local algebras
of the fiber. Filter each by powers of its maximal ideal. The matrices are
block triangular with the matrix at $x$ appearing on the diagonal $e_x$
times, where $e_x$ is the length at $x$. The kernel of the projection
from the block triangular group to its diagonal blocks is a locally finite
$p$-group. Hence the projection induces an isomorphism on homology with
our coefficients. In degree three the block diagonal map from $\SL_2(k)^d$
adds the classes of the blocks. Indeed $\SL_2(k)$ is perfect, so the
K\"unneth formula has only the individual third homology groups in this
degree. All the block inclusions are conjugate in $\SL_{2d}(k)$, since
a change of basis can be multiplied by a scalar to have determinant one.
By Lemma~\ref{lem:3.3} the sum $\sum_{t(x)=a}e_x\,x_*c$ is independent
of $a$. The fibers over $-1$ and $0$ are the zero and pole divisors of
$u$ respectively, including multiplicities. This proves the claim.

Choose a finite field $\F_s$ over which the curve, the points of $S$ and
a bar cycle representing $c$ are defined. Let $\pi$ denote the $s$-power
Frobenius on geometric points. By Lemma~\ref{lem:3.3},
\[
 L(\pi D)=s^2L(D).
\]
On principal divisors supported on $C$, the claim shows that
$L(\operatorname{div}u)$ factors through the values of $u$ at $S$.
These values can be prescribed arbitrarily in $(k^\times)^S$ by weak
approximation. Frobenius raises them to the $s$-th power. Hence the
image of this homomorphism is killed by $s^2-s$. Since $(k^\times)^S$
is divisible, the image is zero.

Consequently $L$ on divisors of degree zero factors through the Jacobian
$J(k)$ of $\overline C$. Every divisor class has a representative away
from $S$ by weak approximation. The induced map vanishes on
$(\pi-[s^2])J(k)$. If $V_s$ denotes Verschiebung, then
\[
 \pi-[s^2]=\pi(1-[s]V_s).
\]
The second factor has identity differential and is therefore an isogeny.
Both factors are surjective on $k$-points. Thus $L([x]-[y])=0$ for all
$x,y\in C(k)$.

In higher dimension two given points can be joined by an irreducible
curve in $Y$ by successive general hypersurface sections of sufficiently
large degree through the points. Apply Bertini's irreducibility theorem
away from the two base points and take the closure at each step. Pull
back to the normalization of the curve and apply the preceding argument.
The assertion in dimension zero is immediate.
\end{proof}

\subsection{Reduction to finitely many algebraic solutions}

\begin{prop}\label{prop:3.5}
From $n$ one can compute a finite Galois extension $F\subset\C$ of $\Q$,
a finite exceptional set of rational primes and a partition of each system
into finitely many locally closed pieces over $F$ with a point $y$ over
$F$ on each piece. These data have the following properties.
\begin{enumerate}
\item On each piece every complex solution has the same value of $V$ as $y$.
\item Suppose $p$ splits completely in $F$ outside the exceptional set and
$w$ is a place above $p$. The reduced pieces partition the solutions over
$\F_p$. For $x$ in the reduced piece with section $y$,
\[
 15J_{\F_p}(z_p(x))=15J_{\F_p}(z_p(y\bmod w)) \qquad\text{in }H_3(\SL_2(\F_p),\Z_{(\ell)})\qquad(\ell\neq p).
\]
In particular the values of $k_\omega$ agree for all primes
$r\geqslant 11$ dividing $p-1$ and all twists of order $r$.
\end{enumerate}
\end{prop}

\begin{proof}
We keep track of the exceptional primes in order to construct the
sequences in Theorem~\ref{thm:1.1}.

Over $\overline{\Q}$ partition the reduced locus of each system into
smooth integral locally closed affine pieces. Refine them so that one
entry in each matrix is invertible. One may take each piece isomorphic
to a principal open of an irreducible affine hypersurface on which one
partial derivative is invertible. In fact a separating transcendence
basis and the primitive element theorem give a birational hypersurface
for each positive-dimensional irreducible component. Restrict the
birational maps to inverse isomorphisms on dense opens, shrink to a
principal open in the hypersurface and proceed on the complement by
induction on dimension. Points can be given by $X=0$.

For an explicit search, enumerate finite descriptions of these pieces,
the hypersurface equations, the open conditions, inverse regular maps
given by fractions, the matrix pivots and one algebraic point of each
piece. One can use basic locally closed pieces, shrinking the dense opens
further as needed. Check absolute irreducibility of a polynomial by
testing for factors of positive degrees bounded by its degree. This and
all the other tests are polynomial equalities and inequations over
$\overline{\Q}$. For example, for the inverse maps check that denominators
are nonvanishing on the appropriate piece and that both composites are
the identity. Test emptiness of each possible failure of the partition
and of these identities by adjoining inverses for the inequations and
using the Nullstellensatz. These are terminating tests by polynomial
ideal membership. The preceding construction guarantees a successful
finite description.

Take $F$ to contain the coefficients and chosen points and pass to a
Galois closure. Clear denominators in all identities, including the
certificates $1=\sum h_i f_i$ for the empty failure loci. In particular
include the tests for absence of factorizations and preserve the degree
of each hypersurface equation. Exclude primes under all inverted elements,
section denominators and nonzero values required at the sections. Include
$2,3,5,7$. This preserves the partition, the inverse maps, the unit
entries and the sections, and gives smooth geometrically integral pieces
in every remaining fiber.

On each piece over the localized ring of integers form the class
$\beta(z)$ of Lemma~\ref{lem:3.2} using the coordinate ring. Indeed this
ring is a domain since the hypersurface is smooth over the base and its
generic fiber is integral. The matrix identities hold in this ring.
Reduce the class at $w$ and extend scalars to $\overline{\F}_p$.
By Lemma~\ref{lem:3.4} the two evaluations at $x$ and $y\bmod w$ agree.
By Lemma~\ref{lem:3.3} they already agree over $\F_p$ with coefficients
in $\Z_{(\ell)}$ for every $\ell\neq p$. This proves (2) by
\eqref{eq:3.3}. For $\ell=r\geqslant 11$, projecting back to the
projective group multiplies $z_p$ by $60$, a unit in $\Z_{(r)}$. Thus the
order $r$ actions agree. The same holds in the linear case since the
central kernel has order two.

We prove (1) by the differential of the Bloch--Wigner dilogarithm. Use
the absolute cycle obtained by filling $15\partial z$ in the proof of
Lemma~\ref{lem:3.2}. Its signed volume is $15V(z)$. Subdivide
barycentrically and assign a generic nonzero vector in $\C^2$ to the
barycenter of each face, compatibly on paired faces. More explicitly,
realize the cycle by ordered tetrahedra with paired faces and the given
flat edge labels. Choose a reference vertex of each face and transport
its chosen vector to a common frame in each tetrahedron. There is one
choice for each identified face, including vertices and tetrahedra. The
four faces in a flag have distinct dimensions, so near any given solution
all the determinants in the subdivided tetrahedra can be made nonzero.
The matrices transport vectors up to sign, which suffices for their
projective images. The prism identity for the volume cocycle shows that
this gives the same total volume. One can first use the original vertex
labels on the subdivision by the last vertex map, then change the labels
by the prism homotopy.

In each small tetrahedron let $\Delta_{ij}$ be the determinant of the
two vectors and put
\[
 w=\frac{\Delta_{02}\Delta_{13}}{\Delta_{03}\Delta_{12}},\qquad 1-w=-\frac{\Delta_{01}\Delta_{23}}{\Delta_{03}\Delta_{12}}.
\]
Write $x_{ij}$ additively for $\Delta_{ij}$ in the group of nonvanishing
functions modulo signs. Put $E(a,b,c)=a\wedge b+b\wedge c+c\wedge a$
and $E_{ijk}=E(x_{ij},x_{ik},x_{jk})$. Expansion gives
\[
 w\wedge(1-w)=E_{123}-E_{023}+E_{013}-E_{012}.
\]
The determinants on paired faces agree up to sign. Thus the signed sum
vanishes by face cancellation. The map
$f\wedge g\mapsto\log|f|\,d\arg g-\log|g|\,d\arg f$ sends the left hand
side to $d\mathcal D(w)$, where $\mathcal D$ is the Bloch--Wigner
dilogarithm. Hence $15\,dV=0$. The smooth irreducible complex piece is
connected, proving the assertion.
\end{proof}

\section{Proofs of Theorems~\ref*{thm:1.1}--\ref*{thm:1.3}}\label{sec:twists}

\subsection{Prescribing the actions}

Fix $\overline{\Q}\subset\C$ and put
\[
 A=H_3(\SL_2(\overline{\Q}),\Z),\qquad G_F=\Gal(\overline{\Q}/F)
\]
for a number field $F\subset\overline{\Q}$.

\begin{lemma}\label{lem:4.1}
The group $A$ is divisible. For each integer $q>1$, the subgroup $A[q]$
killed by $q$ is cyclic of order $q$ and is generated by the image of the
third homology of the diagonal subgroup of order $q$. The group $A^{G_F}$
is finitely generated.
\end{lemma}

\begin{proof}
Let $\mu\subset\overline{\Q}^{\times}$ be the group of roots of unity.
By \cite[Theorem~8.19 and Corollary~8.20]{Dupont}, $A$ is divisible and
$u\mapsto\operatorname{diag}(u,u^{-1})$ identifies
$H_3(\mu,\Z)\cong\Q/\Z$ with the torsion subgroup of $A$. For $q\mid m$
the square of the first Chern class of a faithful character of $\mu_m$
restricts to a generator of $H^4(\mu_q,\Z)$. Hence by duality
$H_3(\mu_q,\Z)\to H_3(\mu_m,\Z)$ is injective. Taking the direct limit
over $m$ gives the assertion about $A[q]$ since $H_3(\mu_q,\Z)\cong\Z/q$.

The natural map $A\to K_3^{\mathrm{ind}}(\overline{\Q})$ is an
isomorphism by \cite[proof of Corollary~5.3]{Hutchinson}. By Galois
descent \cite[Proposition~11.4]{MS} we have
\[
 A^{G_F}\cong K_3^{\mathrm{ind}}(\overline{\Q})^{G_F} \cong K_3^{\mathrm{ind}}(F).
\]
The latter is a quotient of $K_3(F)$, which is finitely generated
\cite[p.~563]{MS}.
\end{proof}

The signed volume cocycle in \eqref{eq:3.2} defines a homomorphism
$V:A\to\R$. Put
\[
 \Lambda_F=\frac{1}{60}V(A^{G_F})\subset\R.
\]
This is a finitely generated free abelian group. For every solution $z$
over $F$ its signed volume $V(z)$ belongs to $\Lambda_F$, by
Lemma~\ref{lem:3.2} applied over $F$.

\begin{prop}\label{prop:4.2}
Let $F$ be Galois over $\Q$, and let $z_1,\ldots,z_N$ be a finite list of
solutions over $F$ of the systems in Section~\ref{sec:cycles}. Let
$f:\Lambda_F\to\Z$ be a homomorphism and $m>1$ an integer. There are
arbitrarily large primes $p\equiv 1\pmod m$ splitting completely in $F$,
a place $w$ over $p$ and a twist $\omega$ on $\PSL_2(\F_p)$ such that
\begin{equation}\label{eq:4.1}
 \langle\omega,z_i\bmod w\rangle =\frac{f(V(z_i))}{m}\pmod{\Z},\qquad 1\leq i\leq N.
\end{equation}
Here we project a linear solution to the projective group before
evaluation. The character of $\omega$ can be chosen to factor through
$15J_{\F_p}$. Its order divides a power of $m$ and can be taken to be
exactly $m$ for all sufficiently large primes $m$.
\end{prop}

\begin{proof}
Invert finitely many primes in the ring of integers of $F$ so that $2$ is
invertible, all the edge matrices are defined and one entry of each is a
unit. Form $\beta(z_i)$ over this ring by Lemma~\ref{lem:3.2}. Denote
its image in $A^{G_F}$ by $a_i$, so $V(a_i)=60V(z_i)$. First let
$q,h>1$ be relatively prime integers. Put
\[
 H=G_{F(\mu_q)},\qquad c=h^{2[F:\Q]}-1.
\]
Choose $d_i\in A$ with $qd_i=a_i$ and a diagonal generator $\tau$ of
$A[q]$. For $g\in H$ write
\[
 gd_i-d_i=b_i(g)\tau.
\]
Since $H$ fixes $\tau$, the $b_i$ are homomorphisms to $\Z/q$. We claim
that there is a single $g\in H$ with
\begin{equation}\label{eq:4.2}
 b_i(g)=cf(V(z_i))\pmod q\qquad\text{for every }i.
\end{equation}

Choose $\sigma\in G_F$ acting on $\mu_q$ by the power $h^{[F:\Q]}$.
Indeed lift the $h$-th power automorphism of $\Q(\mu_q)$ to
$\overline{\Q}$ and raise the lift to $[F:\Q]$. Its action on $A[q]$
is multiplication by $c+1$, since a power map on a cyclic group acts
on its third homology by the square of the power.

Let $n_1,\ldots,n_N$ be integers with $\sum_i n_i b_i=0$. Then
$d=\sum_i n_i d_i$ is fixed by $H$. For $\gamma\in G_F$ the element
$\gamma d-d$ belongs to $A[q]$. Since $G_F/H$ is abelian, $\gamma$ and
$\sigma$ commute on $d$. Hence
\[
 \gamma(\sigma d-d)-(\sigma d-d) =(\sigma-1)(\gamma d-d)=c(\gamma d-d).
\]
It follows that $e=cd-(\sigma d-d)$ belongs to $A^{G_F}$ and
$qe=c\sum_i n_i a_i$. Applying $\frac{1}{60}V$ and then $f$ gives
\[
 \sum_i n_i cf(V(z_i))=0\pmod q.
\]
Thus every relation on the image of $(b_1,\ldots,b_N)$ holds on the
desired vector. This proves \eqref{eq:4.2}, since a subgroup of
$(\Z/q)^N$ is the common kernel of the linear forms vanishing on it.
This last assertion follows at once from Smith normal form.

Represent the $a_i$ by the cycles over the localized ring above and
$\tau$ by a cycle in the diagonal subgroup of order $q$. Take a finite
Galois extension of $\Q$ containing $F(\mu_q)$, the entries of cycles
representing the $d_i$ and those of chains giving $qd_i=a_i$ and
$gd_i-d_i=cf(V(z_i))\tau$ in homology. By the Chebotarev density
theorem there are infinitely many primes $p$ with a place in this
extension at which arithmetic Frobenius is the restriction of $g$. Indeed,
the theorem prescribes the conjugacy class and the choice of place gives
the specified element. Such $p$ split completely in $F(\mu_q)$. Exclude the primes dividing $q$,
those inverted above and those under any denominator in the cycles and
chains. Let $w$ be the induced place of $F$.

Reduction at the chosen place replaces $g$ on matrix entries by the
$p$-th power map. Work in the direct sum of
$H_3(\SL_2(\overline{\F}_p),\Z_{(\ell)})$ over $\ell\mid q$.
By Lemma~\ref{lem:3.3} the reduced identities become
\begin{equation}\label{eq:4.3}
 q\bar d_i=\bar a_i,\qquad (p^2-1)\bar d_i=cf(V(z_i))\bar\tau.
\end{equation}
The element $\bar\tau$ generates the subgroup killed by $q$. For $x$
in the corresponding direct sum over $\F_p$ choose $y$ over
$\overline{\F}_p$ with $qy=x$ and put
\[
 x\longmapsto(p^2-1)y.
\]
This homomorphism is well defined since $q\mid p-1$, and takes values in
the subgroup generated by $\bar\tau$ since $(p^2-1)x=0$. It is onto.
Indeed on the $\ell$-part a generator of order $\ell^{v_\ell(p^2-1)}$
maps to an element of order $\ell^{v_\ell(q)}$ by Lemma~\ref{lem:3.3}.

Send $\bar\tau$ to $\frac1q\bmod\Z$ and precompose the resulting
character with $15J_{\F_p}$ on the third homology of $\PSL_2(\F_p)$.
The universal coefficient theorem gives a twist of order dividing $q$.
By \eqref{eq:3.3} and \eqref{eq:4.3} its values on the reduced cycles
are $\frac cq f(V(z_i))$ modulo $\Z$. For $q$ prime to $60$ it has
order exactly $q$, since projection from the linear group followed by
$15J_{\F_p}$ is multiplication by $60$ on third homology.

Finally take $h=m+1$ and let $c_0$ be the largest divisor of $c$
supported on the primes dividing $m$. Use $q=mc_0$, which is prime
to $h$. Since $\frac cq=\frac1m\frac{c}{c_0}$ and $\frac{c}{c_0}$ is
prime to $m$, multiplying the twist by an inverse of $\frac{c}{c_0}$
modulo $m$ gives \eqref{eq:4.1}. For a prime $m>5$ not dividing
$2^{2[F:\Q]}-1$ we may take $h=2$ and $q=m$ and multiply the resulting twist by the inverse of $2^{2[F:\Q]}-1$ modulo $m$. This proves the
last assertion.
\end{proof}

\begin{prop}\label{prop:4.3}
Let $F$ be a finite Galois extension of $\Q$ and $z_1,\ldots,z_N$ a
finite list of solutions over $F$ in Proposition~\ref{prop:3.5} for
both groups. Given $\varepsilon>0$, there are arbitrarily large primes
$r$ and, for each such $r$, arbitrarily large primes
$p\equiv1\pmod r$ splitting completely in $F$, a place $w$ over $p$
and a twist of order $r$ on $\PSL_2(\F_p)$ such that
\begin{equation}\label{eq:4.4}
 \left|k_\omega(z_i\bmod w)-\frac{\sqrt r}{v_3}V(z_i)\right| <\varepsilon,\qquad 1\leq i\leq N.
\end{equation}
For the linear group use the pullback of $\omega$.
\end{prop}

\begin{proof}
Let $\lambda_1,\ldots,\lambda_d$ be a $\Z$-basis of $\Lambda_F$. Write
$V(z_i)=\sum_j m_{ij}\lambda_j$ and take $\delta>0$ with
$\delta(1+\sum_j|m_{ij}|)<\varepsilon$ for every $i$. There are
arbitrarily large primes $r$ such that
\[
 \left|\frac{\sqrt r}{v_3}\lambda_j -\nint{\frac{\sqrt r}{v_3}\lambda_j}\right|<\delta \qquad\text{for every }j.
\]
Indeed, for each nonzero $\mathbf m\in\Z^d$ the number
$\alpha=\frac1{v_3}\sum_j m_j\lambda_j$ is nonzero. By Bergelson,
Kolesnik, Madritsch, Son and Tichy \cite[Theorem~2.1]{BKMST} the
fractional parts of $\alpha\sqrt r$ for $r$ prime are uniformly
distributed. The assertion follows from Weyl's criterion and is
immediate when $d=0$.

Apply Proposition~\ref{prop:4.2} with $m=r$ and
$f(\lambda_j)=\nint{\frac{\sqrt r}{v_3}\lambda_j}$. Then $f(V(z_i))$
differs from $\frac{\sqrt r}{v_3}V(z_i)$ by less than $\varepsilon$
and has absolute value less than $\frac r2$ for large $r$. It is
therefore the centered exponent in \eqref{eq:4.4}.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:1.1}}

The construction of the sequences does not require a basis of
$\Lambda_F$ or a decision about rational relations between volumes.

For each $n$ apply Proposition~\ref{prop:3.5} to the systems of length
at most $n$. Keep the pieces and sections already chosen for shorter
systems. Take a finite Galois extension $F_n$ containing their fields
of definition and $F_{n-1}$, with $F_0=\Q$. We also include the
splitting fields of the first $n$ monic integral polynomials in a
fixed enumeration, so that the fields exhaust $\overline{\Q}$. Extend
the models by base change and keep the union of their exceptional sets.

Starting with $p_0=r_0=7$, enumerate primes
$r>\max\{64n^4,r_{n-1}\}$ and $p>p_{n-1}$ satisfying $r\mid p-1$,
with $p$ split completely in $F_n$ and outside the exceptional set.
Enumerate places $w$ above $p$ and order $r$ twists of
$\PSL_2(\F_p)$. For every section of every system test
\eqref{eq:4.4} with $\varepsilon=\frac1{8n}$. Use the first successful
tuple in the following search.

The finite group calculations use the integer bar differentials
through degree four and Smith normal form. They give the characters
on $H_3(G,\Z)$ and the relative evaluations by \eqref{eq:2.1}. The
signed volumes in \eqref{eq:3.2} can be approximated with certified
error. For instance, after checking for repeated vertices and real
cross-ratios, use the three dihedral angles of each positively oriented
ideal tetrahedron, reversing the orientation first when necessary. Its
volume is the sum of their Lobachevsky functions
\[
 \Lambda(\theta)=\frac12\sum_{j=1}^{\infty}\frac{\sin(2j\theta)}{j^2}.
\]
The tail after $k$ terms is at most $\frac1{2k}$. Use a fixed
enumeration of finite descriptions and at step $l$ test the first $l$
candidates to precision $2^{-l}$, accepting only if all strict
inequalities are certified. Choose the first in case of a tie.
Proposition~\ref{prop:4.3} guarantees termination. This is a
computability assertion and gives no practical bound on the size of
the primes.

\begin{proof}
For each system of length $s\leq n$ the set of exponents at $p_n$ is
\begin{equation}\label{eq:4.5}
 \left\{\nint{\frac{\sqrt{r_n}}{v_3}V(z)}\ \middle|\ z\text{ a complex solution}\right\}.
\end{equation}
Indeed, by Proposition~\ref{prop:3.5} it suffices on both sides to use the chosen sections. For these the equality and the error bound $1/(8n)$ follow from \eqref{eq:4.4}.

We first apply \eqref{eq:4.5} to all the systems of length at most $n$. By Lemma~\ref{lem:3.1}(1), an integral relative bar cycle of norm $s$ with $0<s\leq n$ occurs in a system of length $s$. On its complex solutions $|V(z)|\leq sv_3$. Thus \eqref{eq:4.5} gives \eqref{eq:1.3}. The pullback twist still has order $r_n$, since the kernel of the projection has order two and $r_n$ is odd. Hence $(p_n,r_n,\omega_n)\in\mathcal A_n$ for either group.

Now fix a triangulation of $M$ with at most $n$ tetrahedra. Taking the union in \eqref{eq:4.5} over the systems belonging to the triangulation gives \eqref{eq:1.4} by Lemma~\ref{lem:3.1}(2). Since $\mathcal V_{\mathcal G}(M)$ is symmetric about zero and there are no ties in the rounding,
\[
 j_+=-j_-=\nint{\frac{\sqrt{r_n}}{v_3}\RVol_{\mathcal G}(M)}.
\]
By \eqref{eq:3.2} we have $\RVol_{\mathcal G}(M)\leq nv_3$, so $j_+-j_-\leq 2n\sqrt{r_n}+1<(r_n-1)/2$. Lemma~\ref{lem:2.2} gives $d_{p_n,\omega_n}(M)=2j_+$, proving \eqref{eq:1.5}. For fixed $M$ the triangulation bound holds for all sufficiently large $n$. Dividing by $\sqrt{r_n}$ and taking the limit gives \eqref{eq:1.6}.

For fixed $n$ the triples of the sequence with index at least $n$ belong to $\mathcal A_n$. Hence by \eqref{eq:1.6} the supremum in \eqref{eq:1.7} is at least $\RVol_{\mathcal G}(M)/v_3$. Taking the infimum gives the lower bound. The upper bound is Proposition~\ref{prop:2.3}.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:1.2}}

\begin{proof}
Let $\rho_0$ be the holonomy of $M$. Its absolute volume is $\Vol(M)$ \cite[Section~2]{BBI}. Each peripheral subgroup has image conjugate into the upper unipotent subgroup. Moreover $\rho_0$ lifts to $\SL_2(\C)$ \cite{Culler}, and at the cusps the lifted matrices are unipotent up to a central sign. Thus $\rho_0$ and its complex conjugate give the two volumes $\Vol(M)$ and $-\Vol(M)$ for either group.

By Lemma~\ref{lem:2.1} and the Gromov--Thurston proportionality principle \cite{Gromov,Kuessner},
\[
 \Vol(M)\leq\RVol_{\SL_2}(M)\leq\RVol(M)\leq v_3\|M,\partial M\|=\Vol(M).
\]
Thus \eqref{eq:1.5} gives \eqref{eq:1.8}, including the error estimate. The first equality in \eqref{eq:1.9} follows from \eqref{eq:1.6}. For the second, both bounds in \eqref{eq:1.7} are equal to $\Vol(M)/v_3$.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:1.3}}

\begin{proof}
Fix a triangulation of $M$ once and for all. We first explain why the
reductions contributing to the highest and lowest exponents can be
counted on fixed algebraic sets. This step requires more than equality
of the sets in \eqref{eq:4.5}.

Choose a finite presentation with $a$ generators, and fix words for
the peripheral maps and paths as in Lemma~\ref{lem:2.1}. For the
linear group use the algebraic set of tuples $X_M$. For the projective
group take independent lifts of the $a$ generator matrices and the $b$
frames to $\SL_2$, allowing both signs on each relator and both signs
in the peripheral condition. Every projective tuple over $\F_p$ then
has exactly $2^{a+b}$ lifts. In both cases the edge matrices of
Lemma~\ref{lem:2.1} are words in the matrices of these tuples.
Partition by the diagonal signs on all boundary edges and in the
projective case also by the signs of the face equations. We thus have
regular maps on finitely many pieces to the systems of the fixed
triangulation.

Pull back the partitions used in Proposition~\ref{prop:3.5}. On every
piece of this partition the complex volume equals the volume of its
section in the system. At $p_n$ each point of the reduced piece has
the exponent of that section, by the proof of
Proposition~\ref{prop:3.5}. Here it is important that the earlier
sections are retained. One restricts the chosen place of $F_n$ to the
original field of definition. The partition identities, including
emptiness of any empty pullbacks, persist for large $n$ by clearing
denominators, since the $F_n$ exhaust $\overline{\Q}$ and $p_n$ tends
to infinity. The finite set of distinct complex volumes of the pieces
is independent of $n$. By \eqref{eq:4.4} distinct volumes give
distinct exponents for large $n$. Consequently the two sets of tuples
to count are precisely the reductions of the complex loci of volumes
$\Vol(M)$ and $-\Vol(M)$.

For each of the two signs, volume rigidity \cite[Theorem~1]{BBI}
gives a single conjugacy class of projective representations. The
centralizer is trivial by Zariski density. In the linear case the
lifts form a torsor under $H^1(M,\F_2)$, and no two of them are
conjugate. In the projective case independent choices of the lifts of
the generator matrices give $2^a$ conjugacy classes of lifted matrices.
Thus before choosing frames, each of the two extremal loci is the
disjoint union of $2^h$ copies of $\PGL_2$ in the linear case and
$2^a$ copies in the projective case. Indeed, in characteristic zero
the orbit map from $\PGL_2$ is an isomorphism onto the orbit since
its stabilizer is trivial.

Each peripheral subgroup fixes a unique line. The frame at the
corresponding torus is a determinant-one matrix whose first column
spans that line. Over the orbit the line varies algebraically by
transport of the original line. All these descriptions hold over a
number field after a finite extension. To see this, choose an
algebraic point of each nonempty extremal piece, which is possible
since the pieces are constructible over $\overline{\Q}$. The orbit
maps, their inverses on finite open covers and the fixed lines are
defined over a common finite extension. The equalities of the
constructible sets and the identities of these maps persist after
removing finitely many primes, by clearing denominators as in
Proposition~\ref{prop:3.5}. This counts points of the reduced loci
without assuming that every rational conjugacy class over $\F_p$ is
an $\SL_2(\F_p)$-orbit.

Write $p=p_n$. Each copy contributes $p(p^2-1)$ choices of the
generator matrices. At each torus there are $p-1$ choices of the first
column and $p$ choices of the second. Dividing by the number of lifts
in the projective case and using \eqref{eq:2.2} gives
\[
 a_{j_+}=a_{j_-}= \begin{cases} \displaystyle\frac{2^a p(p^2-1)(p(p-1))^b} {2^{a+b}\cdot\frac{p(p^2-1)}{2}\cdot p^b} =2\left(\frac{p-1}{2}\right)^b &\text{for }\PSL_2(\F_p),\\[10pt] \displaystyle\frac{2^h p(p^2-1)(p(p-1))^b}{p(p^2-1)(2p)^b} =2^h\left(\frac{p-1}{2}\right)^b &\text{for }\SL_2(\F_p). \end{cases}
\]
Multiplying the two extreme coefficients as in Lemma~\ref{lem:2.2} gives \eqref{eq:1.10}.
\end{proof}

\subsection{Two evaluations of the polynomial}\label{sec:evaluations}

Let $P_n=P_{M,p_n,\omega_n}$. Fix a triangulation of $M$ and take $n$ at least the number of tetrahedra. Consider the Laurent polynomial $P_n(t+t^{-1})$. By \eqref{eq:2.3} its coefficient of $t^l$ is $\sum_j a_{j+l}a_j$. Hence its support is precisely the set of differences of elements of $E_{p_n,\omega_n}(M)$. By \eqref{eq:1.4} this gives
\[
 \operatorname{supp}P_n(t+t^{-1})=\left\{\nint{\frac{\sqrt{r_n}}{v_3}(v-v')}\ \middle|\ v,v'\in\mathcal V_{\mathcal G}(M)\right\}.
\]
Indeed, the error on subtracting two rounded values is less than $1/(4n)$. For the projective group the support scaled by $v_3/\sqrt{r_n}$ thus converges to $D_M$ in the Hausdorff metric. In Section~\ref{sec:profinite} we use twists of prime power order to recover $D_M$ when the embeddings of the cyclotomic fields are allowed to vary.

We now evaluate $P_n(t+t^{-1})$ at $t=p_n$ and at $t=1$. The first evaluation uses the gap between the two largest differences of representation volumes when $\RVol_{\mathcal G}(M)>0$. The second uses conjugation by the diagonal subgroup.

\begin{cor}\label{cor:4.4}
Let $M$ be a compact connected oriented $3$-manifold with empty or toroidal boundary. For all sufficiently large $n$ the
polynomial $P_n$ is nonzero. Put $d_n=\deg P_n$ and $c_n=\lc(P_n)$ for
these $n$. For either group there exists $\delta>0$ depending on $M$ such that
\[
 P_n(p_n+p_n^{-1}) =c_np_n^{d_n}\left(1+O_M\left(p_n^{-\delta\sqrt{r_n}}\right)\right).
\]
In particular,
\[
 \RVol_{\mathcal G}(M)=\frac{v_3}{2}\lim_{n\to\infty} \frac{\log P_n(p_n+p_n^{-1})}{\sqrt{r_n}\log p_n}.
\]
\end{cor}

\begin{proof}
Put $p=p_n$ and $r=r_n$. For a fixed triangulation and all large $n$,
\eqref{eq:2.3} gives
\[
 P_n(p+p^{-1})=\sum_{j,k}a_j a_k p^{j-k}.
\]
The sum of the coefficients is bounded by a fixed power of $p$, by
counting choices of images of generators and frames. On the other hand
$c_n=a_{j_+}a_{j_-}\geq (|G||U|^b)^{-2}$ by \eqref{eq:2.2} and
Lemma~\ref{lem:2.2}. Thus $\log c_n=O_M(\log p)$.

If $\RVol_{\mathcal G}(M)=0$, then $P_n$ is constant for all large $n$
by \eqref{eq:4.5}. Otherwise, among the finitely many differences of
complex volumes given by Proposition~\ref{prop:3.5}, the largest is
$2\RVol_{\mathcal G}(M)$ and is separated from the others by some
$\eta>0$. By \eqref{eq:4.5}, for all large $n$ every exponent
difference below $d_n$ is at most $d_n-\frac{\eta}{2v_3}\sqrt r$.
Taking $\delta=\frac{\eta}{4v_3}$ proves the first assertion. The
limit follows from \eqref{eq:1.6}.
\end{proof}

\begin{cor}\label{cor:4.5}
Let $M$ be any closed connected oriented $3$-manifold. For the linear
group put $p=p_n$. For all sufficiently large $n$, the number
$p(p^2-1)\sqrt{P_n(2)}$ is an integer and its least nonnegative residue
$R_n$ modulo $\frac{p-1}{2}$ satisfies
\[
 R_n= \begin{cases} |H_1(M,\Z)| & \text{if }H_1(M,\Z)\text{ is finite},\\ 0 & \text{otherwise}. \end{cases}
\]
\end{cor}

\begin{proof}
Fix a triangulation. For large $n$ condition \eqref{eq:1.3} implies
the degree bound of Lemma~\ref{lem:2.2}. Evaluating \eqref{eq:2.3} at
$2$ gives
\[
 p(p^2-1)\sqrt{P_n(2)}=|\Hom(\pi_1(M),\SL_2(\F_p))|.
\]
The diagonal subgroup modulo the center acts by conjugation. Every
noncentral diagonal matrix has centralizer the diagonal subgroup.
The action is therefore free outside the diagonal representations.
Thus the integer above is congruent to
$|\Hom(H_1(M,\Z),\F_p^\times)|$ modulo $\frac{p-1}{2}$. If $H_1(M,\Z)$
has positive rank this count is divisible by $p-1$. Otherwise let $e$
be its exponent. For large $n$, $F_n$ contains $\Q(\mu_e)$ and hence
$e\mid p_n-1$. The count then equals $|H_1(M,\Z)|$, which is eventually
smaller than the modulus.
\end{proof}

\section{Galois conjugacy and profinite degree}\label{sec:profinite}

Throughout this section $G=\PSL_2(\F_p)$ and $U$ is its upper unipotent
subgroup. For a twist $\omega$ of order prime to $p$ let
\[
 S_\omega(M)=\{\langle\omega,z(x)-z(y)\rangle\mid x,y\in X_M(\F_p)\} \subset\Q/\Z.
\]
The list of $|\DW_{G,j\omega}(M)|^2$, with $j$ taken modulo the order of
$\omega$, determines $S_\omega(M)$ by Fourier inversion. Indeed these
numbers are the Fourier transform of the positive weights of the action
differences. We also compare the supports when only one squared absolute
value is given.

\subsection{Differences of volumes}

Fix triangulations of $M$ and $N$ and take a common finite Galois extension
$F$ and partitions as in Proposition~\ref{prop:3.5}. For $X=M,N$ we have
$D_X\subset\Lambda_F$ and
\[
 D_X=\{V(z(y))-V(z(y'))\mid y,y'\text{ are sections for }X\}.
\]
Here we use all the sections for the projective systems belonging to the
triangulation. The equality follows from Lemma~\ref{lem:3.1} and
Proposition~\ref{prop:3.5}. Complex
conjugation changes the sign of the volume. Thus
\begin{equation}\label{eq:5.1}
 \max D_X=2\RVol(X).
\end{equation}

\begin{lemma}\label{lem:5.1}
For any homomorphism $L:\Lambda_F\to\Z$ and any integer $m>1$ there are
arbitrarily large primes $p\equiv1\pmod m$ and a twist $\omega$ on
$\PSL_2(\F_p)$ of order dividing a power of $m$ such that simultaneously
for $X=M,N$,
\begin{equation}\label{eq:5.2}
 S_\omega(X)=\left\{\frac{L(a)}{m}\bmod\Z\ \middle|\ a\in D_X\right\}.
\end{equation}
\end{lemma}

\begin{proof}
Apply Proposition~\ref{prop:4.2} to all the sections of both triangulations,
avoiding the exceptional primes. The twist in its proof factors through
$15J_{\F_p}$ at the primes dividing $m$. By Proposition~\ref{prop:3.5}(2)
every solution gives the same action as its section, and conversely every
section reduces to a solution. Now take differences and use
Lemma~\ref{lem:3.1}(2).
\end{proof}

We shall use the elementary fact that a homomorphism from a finitely
generated free abelian group to $\Z$ can be chosen to be injective on
any given finite subset. Indeed send the successive basis elements to
$1,t,t^2,\ldots$ and avoid the finitely many integer roots of the nonzero
polynomials given by the differences.

\subsection{Proof of Theorem~\ref*{thm:1.4}}

\begin{proof}
Choose $L:\Lambda_F\to\Z$ injective on $D_M\cup D_N$. Put $E_M=L(D_M)$
and $E_N=L(D_N)$. Both sets contain zero. If both are singletons there
is nothing to prove. Fix a prime $\ell$ and take $m=\ell^k$ in
Lemma~\ref{lem:5.1}. For sufficiently large $k$ the elements of each
of $E_M$ and $E_N$ are distinct modulo $\ell^{k-1}$. Since at least one
set contains a nonzero integer, \eqref{eq:5.2} shows that the twist is
nontrivial and of $\ell$-power order.

Take $p$ large enough for the hypothesis to apply. By \eqref{eq:5.2}
the two squared absolute values are sums
\[
 \sum_{j=0}^{m-1}a_j\zeta_m^j,\qquad \sum_{j=0}^{m-1}b_j\zeta_m^j,\qquad \zeta_m=e^{\frac{2\pi i}{m}},
\]
with nonnegative rational coefficients supported precisely on $E_M$ and
$E_N$ modulo $m$. This holds even if the twist has order larger than $m$,
since only differences enter these sums. By Galois conjugacy the sums
agree after replacing $\zeta_m$ by $\zeta_m^{u_k}$ in the second one
for some $u_k\in(\Z/m)^\times$. After reducing exponents modulo $m$,
the difference polynomial is divisible by
\[
 \Phi_m(X)=\sum_{j=0}^{\ell-1} X^{j\ell^{k-1}}.
\]
The quotient has degree less than $\ell^{k-1}$. Thus the coefficient
differences are constant in each residue class modulo $\ell^{k-1}$.
A positive constant forces the first support to contain the whole class,
and a negative one does the same for the second support. Both are
impossible since each support meets each class in at most one element.
Consequently
\[
 E_M=u_kE_N \pmod{\ell^k}.
\]
In particular both sets contain a nonzero integer.

There are only finitely many bijections between the two sets of integers.
One bijection therefore occurs for arbitrarily large $k$. For any two
matched pairs $(a,b)$ and $(a',b')$ we have $ab'-a'b\equiv0\pmod{\ell^k}$
for these $k$, hence $ab'=a'b$. For a nonzero matched pair we also
have $v_\ell(a)=v_\ell(b)$, since $u_k$ is a unit. It follows that
\[
 \frac{\max E_M}{\max E_N}=\frac{|a|}{|b|}
\]
has numerator and denominator prime to $\ell$ in lowest terms, by
symmetry of the sets. Since this holds for every prime $\ell$, the
ratio is one. The bijection is therefore multiplication by $1$ or $-1$,
and $E_M=E_N$. The choice of $L$ gives $D_M=D_N$. Now apply
\eqref{eq:5.1}.
\end{proof}

\subsection{Proof of Theorem~\ref*{thm:1.5}}

\begin{proof}
Write $u\in\widehat{\Z}$ for the degree of $f$. By goodness of closed
$3$-manifold groups \cite[Theorem~1.9]{WZ} and asphericity, for $X=M,N$
the natural maps
\[
 H^3_{\mathrm{cont}}(\widehat{\pi_1(X)},\Z/q) \longrightarrow H^3(\pi_1(X),\Z/q) \longrightarrow H^3(X,\Z/q)
\]
are isomorphisms. In the coordinates given by evaluation on the fundamental
classes, $f^*$ is multiplication by $u\bmod q$. Indeed, pairing the
orientation class of $N$ modulo $q$ with $f_*[M]$ gives the reduction of
the degree of \cite[Definition~6.1]{XuDegree}. Equivalently the compatible
scalars on these cohomology groups define $u\in\widehat{\Z}$.

For a twist on $G$ of order prime to $p$ and dividing $q$, precomposition with $f$ gives
\begin{equation}\label{eq:5.3}
 uS_\omega(N)\subset S_\omega(M).
\end{equation}
In fact any representation of $\pi_1(N)$ into the finite group extends to
its profinite completion. Lift the twist to a class with $\Z/q$ coefficients
by the coefficient sequence for multiplication by $q$ on $\R/\Z$.
Naturality of the evaluations gives the asserted multiplication on each
action, hence on every difference. This uses no injectivity or surjectivity
of $f$.

Take any $a\in D_N$, any homomorphism $L:\Lambda_F\to\Z$ and any $m>1$.
For the twist of Lemma~\ref{lem:5.1}, both sets in \eqref{eq:5.3} lie in
$\frac1m\Z/\Z$ even if the order of the twist is larger than $m$.
Thus \eqref{eq:5.2} and \eqref{eq:5.3} give
\[
 uL(a)\in L(D_M)\pmod m.
\]
Take $m=k!$ and let $k$ tend to infinity. Since $D_M$ is finite, some
$b\in D_M$ occurs for arbitrarily large $k$. Thus
\begin{equation}\label{eq:5.4}
 uL(a)=L(b)\qquad\text{in }\widehat{\Z}.
\end{equation}

First take $a=2\RVol(N)\in D_N$. By hypothesis $a\ne0$, so we can choose
$L$ with $L(a)\ne0$. Reducing \eqref{eq:5.4} modulo $|L(a)|$ shows
that $L(a)$ divides $L(b)$ in $\Z$. Multiplication by $L(a)$ is injective
on $\widehat{\Z}$, so $u$ is the integer $L(b)/L(a)$. Now choose $L$
injective on $D_M\cup uD_N$. Applying \eqref{eq:5.4} to every $a\in D_N$
gives $uD_N\subset D_M$. By symmetry and \eqref{eq:5.1},
\[
 2|u|\RVol(N)=\max(uD_N)\leq\max D_M=2\RVol(M).
\]

Finally let $H$ be any open subgroup of $\widehat{\pi_1(N)}$ containing
the image of $f$, and let $d$ be its index. Then $H$ is the completion of
the fundamental group of the corresponding connected degree $d$ cover of
$N$. The inclusion has profinite degree $d$ by \cite[Lemma~6.2]{XuDegree}.
Factoring through $H$ shows that $u$ is divisible by $d$ in
$\widehat{\Z}$, hence in $\Z$. If $u\ne0$, these indices are bounded.
The image is compact and therefore closed. It is the intersection of the
open subgroups containing it. One of maximal index must then equal the
image, by intersecting it with each of the others. This proves the last
assertion.
\end{proof}

\begin{cor}\label{cor:5.2}
The conclusions of Theorem~\ref{thm:1.5} also hold if the hypothesis $\RVol(N)>0$ is replaced by $\|N\|>0$.
\end{cor}

\begin{proof}
There is a connected finite cover $N'$ of $N$ with $\RVol(N')>0$. For hyperbolic $N$ take $N'=N$. Otherwise $N$ is irreducible by asphericity and has a hyperbolic piece since $\|N\|>0$. Apply the theorem of Derbez, Liu and Wang \cite[Theorem~1.6(1)]{DLW}.

Let $M'$ be the connected cover corresponding to the inverse image under $f$ of $\widehat{\pi_1(N')}$, and let $f'$ be the restriction to $\widehat{\pi_1(M')}$. If the covering degrees are $d_M$ and $d_N$, then
\[
 d_M\deg f=d_N\deg f'\qquad\text{in }\widehat{\Z}.
\]
By Theorem~\ref{thm:1.5} the right hand side is an integer. Reduction modulo $d_M$ gives $\deg f\in\Z$ as in the proof of that theorem. Now \eqref{eq:5.4} for the original $M$ and $N$ gives $(\deg f)D_N\subseteq D_M$. The volume inequality and the assertion about the image follow as before.
\end{proof}

\section*{AI Statement}
This manuscript grew out of conversations between the authors and generative AI tools. The text was generated primarily by AI, with minor edits by the authors to improve readability. We share this manuscript because we find the results particularly interesting and believe that, they may open up new ways to study quantum invariants and topological quantum field theories, and to further explore the relationship between quantum topology and hyperbolic geometry. However, human verification of the arguments and proofs in this manuscript is still pending. Hence, the authors claim no responsibility for the manuscript. We will upload a human-written paper for human reading once we have understood and verified the contents of the paper completely.

\authorinfo
\end{document}